\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[margin=31mm,top=28mm,bottom=27mm,headsep=11pt]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[unicode,breaklinks,hidelinks]{hyperref}
\hypersetup{pdftitle={Smallest minors in the positive Grassmannian},
  pdfauthor={},pdfsubject={Counterexamples to the Farber--Postnikov conjecture}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathcal T}
\newcommand{\Gr}{\operatorname{Gr}^{+}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\half}{\tfrac12}
\begin{document}
\title[Smallest minors in the positive Grassmannian]
  {Smallest minors in the positive Grassmannian}
\author{Siyuan Li}
\date{}
\begin{abstract}
We construct points of the positive Grassmannian at which the number of
smallest Pl\"ucker coordinates grows cubically in the number of columns.
We also realize exactly $k(n-k)+1$ smallest coordinates whose index sets
fail to be weakly separated. These examples disprove both assertions of
the Farber--Postnikov conjecture. The construction combines a confluent
Vandermonde matrix with three families of points on the real line.
\end{abstract}
\maketitle

\section{Two counterexamples}

Let $0\le k\le n$, and write $[n]=\{1,\ldots,n\}$. For a real $k\times n$
matrix $A$, let $\Delta_I(A)$ be the determinant of the columns indexed by
$I\in\binom{[n]}k$, taken in increasing order. We require
$\Delta_I(A)>0$ for every $I$, so that $A$ represents a point of
$\Gr(k,n)$. Write
\[
 S(A)=\{I:\Delta_I(A)=\min_J\Delta_J(A)\},\qquad D(k,n)=k(n-k)+1.
\]
The family $S(A)$ depends only on the point, since changing between
representatives with positive maximal minors scales all these determinants by the same positive factor.
Two sets $I,J$ \emph{cross} if four indices in increasing order belong
alternately to $I\setminus J$ and $J\setminus I$. A family is \emph{weakly
separated} if no two of its members cross.

Farber and Postnikov \cite[pp.~5, 12--13, Definitions 3.3 and 5.1, Conjecture 5.7]{FP}
conjectured that $\abs{S(A)}\le D(k,n)$ and that equality forces $S(A)$
to be weakly separated. Both assertions fail.

\begin{theorem}\label{main}
Let $R\in\{8,20\}$ and let $p\ge1$, $q\ge2$, $h\ge0$ be integers. Set
\[
 M=Rp,\qquad k=M+19,\qquad n=3M+19q+h.
\]
There is a real $k\times n$ matrix $A$ with all its maximal minors
positive for which $S(A)$ contains a crossing pair and
\[
 \abs{S(A)}=q\binom{p+2}{2}.
\]
\end{theorem}

For example, fix $R=8$, $p=567$ and $q=556$. Increasing $h$ by $108$
raises $D(k,n)$ by exactly the excess in the first row.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{12pt}
\begin{tabular}{rrrrr}
\toprule
$h$ & $k$ & $n$ & $D(k,n)$ & $\abs{S(A)}$\\
\midrule
0   & 4\,555 & 24\,172 & 89\,355\,436 & 89\,847\,376\\
108 & 4\,555 & 24\,280 & 89\,847\,376 & 89\,847\,376\\
\bottomrule
\end{tabular}
\end{center}
\smallskip
\noindent For $R=20$, $p=q$ and $h=0$, we have $n=79q$ and $k=20q+19$.
Thus $\abs{S(A)}\sim q^3/2$ and $\abs{S(A)}/D(k,n)\sim q/2360$.

The first row also disproves \cite[Conjecture 7.3]{FP}. For these $k,n$
the maximum of $\abs{S(A)}$ exists, since it takes only finitely many
values, and exceeds $D(k,n)$. For each point $A_{\mathcal S}$ in the proposed
classification, the smallest minors are indexed precisely by the maximal
weakly separated family $\mathcal S$, which has size $D(k,n)$
\cite[pp.~12, 17]{FP}.

\newpage
\section{Prescribing the minors of block prefixes}

The two factors in Theorem~\ref{main} will come from independent choices
of a label and a weak composition of $p$ into three parts. To realize
these choices by column sets, we first reduce the problem to minimizing
a function of the number of columns chosen in each block.

Let $z_1<\cdots<z_m$ be real numbers. Assign each $z_s$ a block of
$N_s$ consecutive columns in this order, where $\sum_s N_s=n$.
For a vector $c$ of integers with $0\le c_s\le N_s$ and $\sum_s c_s=k$,
let $P(c)$ take the first $c_s$ columns in each block. Given arbitrary
functions $H_s:\{0,\ldots,N_s\}\to\R$, put
\begin{equation}\label{cost}
 F(c)=\sum_s H_s(c_s)+\sum_{s<u}c_sc_u\log(z_u-z_s).
\end{equation}

\begin{lemma}\label{prefix}
There is a real $k\times n$ matrix with all maximal minors positive
whose smallest minors are indexed precisely by the $P(c)$ for which
$F(c)$ is minimal.
\end{lemma}

\begin{proof}
For $k=0$ the only minor is the empty determinant, equal to $1$.
Otherwise start with the matrix
\[
 V_{a,(s,j)}=[Y^j](z_s+Y)^a,\qquad
 0\le a<k,\quad 0\le j<N_s,
\]
where brackets denote coefficient extraction. List the columns of $P(c)$
as $(s_b,j_b)$ for $0\le b<k$, in order. Replace the monomials $X^a$
defining the rows by the monic polynomials
\[
 Q_a(X)=\prod_{d<a}(X-z_{s_d}).
\]
The change of basis is unit triangular, so the determinant is unchanged.
The entry in row $a$ and column $b$ is now
$[Y^{j_b}]Q_a(z_{s_b}+Y)$. It vanishes for $a>b$, since the product then
contains at least $j_b+1$ factors $Y$. For $a=b$ it contains exactly
$j_b$ such factors, one for each preceding column of the same block.
Multiplying the remaining constant terms along the
diagonal gives
\[
 \Delta_{P(c)}(V)=
 \prod_b\prod_{\substack{d<b\\s_d\ne s_b}}(z_{s_b}-z_{s_d})
 =\prod_{s<u}(z_u-z_s)^{c_sc_u}.
\]
Scale column $(s,j)$ by $\exp(H_s(j+1)-H_s(j))$. The prefix minors
now have the values
\[
 \Delta_{P(c)}=\exp\bigg(F(c)-\sum_s H_s(0)\bigg)>0.
\]
Let $L$ be their largest value.

We next raise every other minor above $L$ without changing any prefix
minor, even though the other minors may initially have either sign or
vanish. Process all other $k$-sets in order of increasing sum of column indices,
breaking ties arbitrarily. In the current set $I$ some block has two
adjacent columns $u,u+1$ with only the latter selected. Add $t>0$ times
column $u$ to column $u+1$. This preserves all prefix minors. For any
set $J$ containing $u+1$ but missing $u$, its minor changes to
\[
 \Delta_J+t\Delta_{J^-},\qquad
 J^-=(J\setminus\{u+1\})\cup\{u\}.
\]
Adjacency ensures the positive sign. All other minors are unchanged.
For $J=I$ or any previously processed $J$ affected by this operation,
$J^-$ has smaller index sum, hence is a prefix or has already been
processed. Its minor is therefore positive by induction. We can take
$t$ large enough to raise the current minor above $L$ while keeping
all previously processed minors above $L$. After finitely many steps
this proves the claim.
\end{proof}

\newpage
\section{Three families with a common label}

We shall use three distinguished sites $0,-1,\infty$ to encode a weak
composition. The label will select one site from each of three families
on the positive real axis. To keep the two choices independent, we need
the interactions of the three selected sites with $0$ and $-1$ to be
constant when their labels agree. We arrange for the interactions
among the three sites to penalize any disagreement.

Fix integers $q\ge2$ and $M\ge1$. Write $\T=\{0,\ldots,q-1\}$ and
$w=(9,4,6)$. For $X=(X_1,X_2,X_3)$ with positive entries put
\[
 G_0(X)=\sum_{d=1}^3 w_d\log X_d,\qquad
 G_1(X)=\sum_{d=1}^3 w_d\log(1+X_d).
\]

\begin{lemma}\label{label}
There are distinct positive numbers $X_{d,r}$, $1\le d\le3$, $r\in\T$,
with $X_{1,i}<X_{2,j}<X_{3,\ell}$ for all $i,j,\ell$ and with the first
and third families increasing in $r$. There are also real numbers
$g_{d,r},K,L$ with the following property. For all $r_1,r_2,r_3\in\T$
and all integers $0\le a,b\le M$, set $X_d=X_{d,r_d}$. Then
\begin{equation}\label{energy}
 \begin{aligned}
 E={}&\sum_d g_{d,r_d}+\sum_{d<e} w_dw_e\log(X_e-X_d)\\
     &+a\big(G_0(X)-K\big)+b\big(G_1(X)-L\big)\ \ge 0,
 \end{aligned}
\end{equation}
with equality if and only if $r_1=r_2=r_3$.
\end{lemma}

\begin{proof}
\emph{Two constant interactions.}
Let $\alpha=(-1,0,1)$ and
$\beta(r,s)=(2r,-9r+3s,3r-2s)$. For $t>0$ put
\[
 A_d=\exp(t^2\alpha_d),\qquad
 X_d(r,s)=\exp\big(t^2\alpha_d+t^3\beta_d(r,s)\big).
\]
Take $K=G_0(A)$ and $L=G_1(A)$. Since $\sum_d w_d\beta_d=0$,
we have $G_0(X(r,s))=K$ identically. To impose the other equality,
use the expansion
\[
 \log(1+e^x)=\log 2+\tfrac12 x+\tfrac18 x^2+O(x^3)
 \qquad (x\to0).
\]
The linear terms in $\beta$ from $x/2$ cancel. Subtracting the value
at $A$ leaves
\[
 G_1(X(r,s))-L
 =\frac{t^5}{4}\sum_d w_d\alpha_d\beta_d(r,s)+O(t^6)
 =-3st^5+O(t^6).
\]
The remainder is uniform for $r\in\T$ and $\abs{s}\le1$, as $\beta$
is bounded there. For every sufficiently small $t>0$, the difference
is positive at $s=-\sqrt t$ and negative at $s=\sqrt t$ for every $r$.
Continuity gives a root $s_r$ between these values. Set
$X_{d,r}=X_d(r,s_r)$. For every common label the two identities
\begin{equation}\label{exact}
 G_0(X)=K,\qquad G_1(X)=L
\end{equation}
hold exactly. Since $\abs{s_r}\le\sqrt t$, with $v=(2,-9,3)$ we have
\begin{equation}\label{scales}
 \frac{X_{d,r}-A_d}{t^3}\longrightarrow v_dr,\qquad
 \frac{A_e-A_d}{t^2}\longrightarrow \alpha_e-\alpha_d
 \qquad(t\downarrow0).
\end{equation}
The nonzero slopes $v_d$ give distinct sites within each family. The
larger gaps of order $t^2$ separate the families and give the claimed
ordering for small $t$.

\newpage
\emph{Removing the diagonal terms.}
For $d<e$ abbreviate $P=A_d$, $Q=A_e$, $x_i=X_{d,i}$, $y_j=X_{e,j}$.
By \eqref{scales} all four differences in the following ratio are
positive for small $t$. Put
\[
 Z(i,j)=\log\frac{(y_j-x_i)(Q-P)}{(Q-x_i)(y_j-P)},\qquad
 J_{de}(i,j)=Z(i,j)-\half Z(i,i)-\half Z(j,j).
\]
Then $J_{de}(i,i)=0$ for every $i$. The correction to the original
logarithm splits into two functions, one for each label. Indeed,
\begin{align*}
 J_{de}(i,j)={}&\log(y_j-x_i)\\
 &+\big(\half\log(Q-P)-\log(Q-x_i)-\half Z(i,i)\big)\\
 &+\big(\half\log(Q-P)-\log(y_j-P)-\half Z(j,j)\big).
\end{align*}
For the pair $d<e$, the second line multiplied by $w_dw_e$ contributes
to $g_{d,i}$, and the third line multiplied by $w_dw_e$ contributes to
$g_{e,j}$. Define each $g$ as the sum of its two contributions, one
from each other family. The first
line of \eqref{energy} is then $\sum_{d<e}w_dw_e J_{de}(r_d,r_e)$.
Together with \eqref{exact} this gives $E=0$ whenever all labels agree.

\emph{The cost of unequal labels.}
Direct subtraction yields
\[
 e^{Z(i,j)}-1=\frac{(x_i-P)(y_j-Q)}{(Q-x_i)(y_j-P)}.
\]
By \eqref{scales} the quotient on the right, divided by $t^2$, tends
to $v_dv_e\,ij/(\alpha_e-\alpha_d)^2$. The same holds for $Z(i,j)/t^2$
by $\log(1+u)=u+O(u^2)$ near zero. Subtracting the diagonal terms gives
\[
 \lim_{t\downarrow0}\frac{w_dw_eJ_{de}(i,j)}{t^2}
 =-\frac{w_dw_e v_dv_e}{2(\alpha_e-\alpha_d)^2}(i-j)^2.
\]
Even for mixed labels $G_0(X)-K$ and $G_1(X)-L$ are $O(t^3)$, since
$X_d-A_d=O(t^3)$ and all sites tend to $1$. Thus
\begin{align*}
 \lim_{t\downarrow0}\frac{E}{t^2}
 &=324(r_1-r_2)^2+324(r_2-r_3)^2-\tfrac{81}{2}(r_1-r_3)^2\\
 &\ge 243\big((r_1-r_2)^2+(r_2-r_3)^2\big),
\end{align*}
where we used $(u+v)^2\le2u^2+2v^2$. This bound is strictly positive
unless all labels agree. There are only finitely many choices of labels
and of $a,b$, so a single positive $t$ gives all the required strict
inequalities while preserving the exact equalities.
\end{proof}

\section{Counting the minima}

\begin{proof}[Proof of Theorem~\ref{main}]
Use the sites $X_{d,r}$ from Lemma~\ref{label}, each with capacity
$w_d$, and three more sites $0,-1,\infty$ with capacities $M,M,M+h$.
The capacities sum to $n$. Temporarily replace the distances in
\eqref{cost} by $\rho(x,y)=\abs{x-y}$ for finite sites and
$\rho(x,\infty)=\rho(\infty,x)=1$ for finite $x$. In particular, the
three extra sites are at pairwise distance one. The advantage of this
convention is that the counts at those sites do not interact with one
another. We remove the point at infinity before applying
Lemma~\ref{prefix}.

\newpage
\emph{Admissible counts.}
For a count vector $\boldsymbol c$ of total $k$, write $a,b,c$ for
the counts at $0,-1,\infty$, and $u$ for the sum at all $X_{d,r}$.
Call the counts admissible if each $X_{d,r}$ contributes either zero
or its full capacity and each of $a,b,c$ belongs to
$\{0,R,2R,\ldots,pR\}$. In particular, increasing $h$ never changes
the admissible choices. For admissible counts,
\[
 u=M+19-a-b-c\equiv19\pmod R.
\]
We claim that $u\ge19$. Indeed, for $R=20$ this is
immediate. For $R=8$ the only smaller candidates are $3$ and $11$.
Neither is a nonnegative integer combination of $9,4,6$, since an odd
sum requires a $9$ and the remaining $2$ in the case of $11$ is
unattainable.

If $u=19$ and the counts are admissible, the numbers $i,j,\ell$ of
selected sites in the three families satisfy $9i+4j+6\ell=19$. Parity
and size force $i=1$, and then $2j+3\ell=5$ gives $j=\ell=1$.
Thus exactly one site is selected in each family and $a+b+c=M$.

\emph{Enforcing the counts.}
Let $F_0$ be the cost \eqref{cost} with the distances $\rho$. Give
$X_{d,r}$ cost zero at count zero and $g_{d,r}$ at any positive count.
At $0,-1,\infty$ use costs $-aK,-bL,0$, respectively. For admissible
counts with $u=19$, the interactions with $0$ and $-1$ contribute
$aG_0(X)+bG_1(X)$, so $F_0$ is precisely $E$ in \eqref{energy}.

Add a penalty at each site. For an admissible local count take the
penalty to be that count at $X_{d,r}$ and zero at the three extra
sites. For any inadmissible local count take it to be $20$. Their sum
$P$ is at least $19$, with equality precisely for admissible counts
with $u=19$. Choose $B>\max_{\boldsymbol c}\abs{F_0(\boldsymbol c)}$
over the finite set of all count vectors of total $k$ within capacity.
If $P\ge20$ then
\[
 F_0+BP>-B+20B=19B.
\] When $P=19$, Lemma~\ref{label}
gives $F_0+BP\ge19B$, with equality precisely for a common label.
These choices exist, for instance with $(a,b,c)=(M,0,0)$ and label zero.

\emph{Returning to the real line.}
Put $\phi(x)=\lambda_x=1/(x+2)$ at finite sites and
$\phi(\infty)=0$, $\lambda_\infty=1$. These images are distinct and
$\abs{\phi(x)-\phi(y)}=\lambda_x\lambda_y\rho(x,y)$. Using the images
in \eqref{cost} adds $c_x(k-c_x)\log\lambda_x$ per site $x$ to the
interaction sum, where $c_x$ is its count. Subtract this amount from
the local cost after adding $B$ times the local penalty. This realizes
$F_0+BP$ exactly in \eqref{cost}, with blocks ordered by increasing
$\phi(x)$.

By Lemma~\ref{prefix} the minimizing vectors now index all smallest
minors, without repetitions since the prefix lengths recover the vector.
The triple $(a/R,b/R,c/R)$ is any weak composition of $p$, giving
$\sum_{i=0}^p(p-i+1)=\binom{p+2}{2}$ choices, each with $q$ possible
common labels. This gives the stated count.

Finally, fix the triple and take labels $r<s$. The four sites
$X_{1,r}<X_{1,s}<X_{3,r}<X_{3,s}$ appear in reverse order after $\phi$.
Their blocks belong exclusively to the sets for $s,r,s,r$, respectively.
One column from each witnesses a crossing.
\end{proof}

\par\medskip\begingroup\small\noindent\textbf{Contribution and verification.} Siyuan Li organized the project and maintains its public materials. Codex agents developed the constructions, wrote the proofs and implemented the Lean formalization. Gemini assisted with the source index. The formal checks address Conjecture 5.7. The implication for Conjecture 7.3 is a written deduction. AI also assisted with preparation of this edition. Review to date was internal. No priority claim is made.\par\noindent\href{https://github.com/SatoriYoukai/farber-postnikov-counterexamples/tree/c0bc7310572f46f6c0a2291b5598a08d6cacdf3a}{Public project materials, revision \texttt{c0bc731057}.}\par\endgroup

\begin{thebibliography}{FP}
\bibitem{FP} M. Farber and A. Postnikov,
\emph{Arrangements of equal minors in the positive Grassmannian},
\href{https://doi.org/10.1016/j.aim.2016.03.031}{Adv. Math. \textbf{300} (2016), 788--834}.
Numbering and pages refer to \href{https://arxiv.org/abs/1502.01434v1}{arXiv:1502.01434v1}.
\end{thebibliography}
\end{document}